\documentclass[10pt]{amsart}
\usepackage[letterpaper,margin=0.75in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}{Corollary}
\newtheorem{lemma}{Lemma}
\newcommand{\av}[1]{\langle #1\rangle}
\newcommand{\ls}{\lesssim}
\newcommand{\bd}{\mathrel{\precsim}}
\newcommand{\R}{\mathbb R}
\allowdisplaybreaks[2]
\title{Period-independent bounds on time-averaged energy in the Kuramoto--Sivashinsky equation}
\author{David Darrow}
\author{David Goluskin}
\date{December 23, 2026}
\begin{document}

\begin{abstract}
We consider the spatially averaged energy density of mean-zero solutions of the Kuramoto--Sivashinsky equation on a one-dimensional domain of period $L$. We prove that the infinite-time average of this energy is bounded above by a constant that is independent of $L$ and of the initial condition. This bound has intensive scaling, meaning it is a volume average that is independent of the domain size. We also prove upper bounds that hold for all initial conditions after initial transient times of order $L$: constant bounds on finite-time averages over any length-$L$ time window, as well as bounds on the instantaneous spatially averaged energy that are of order $\log L$ and so allow for logarithmic super-intensive scaling. The proof methods are relatively elementary. We introduce a non-negative auxiliary function based on the difference between the velocity primitive $h=\int^x u$ and its Hopf--Lax regularization. This regularization approximately satisfies the comparison principle for the inviscid Hamilton--Jacobi equation, with an error that grows at most linearly in time. This leads to a differential inequality for the energy integrated over time windows of varying lengths, from which all three bounds follow.
\end{abstract}
\maketitle

\section{Introduction}

The Kuramoto--Sivashinsky equation
\begin{equation}
 u_t+uu_x+u_{xx}+u_{xxxx}=0
 \label{KS}
\end{equation}
was derived independently by Kuramoto and Tsuzuki~\cite{KT} in the study of reaction--diffusion systems and by Sivashinsky~\cite{Sivashinsky} in the study of unstable flame fronts. Owing to its simple form, its resemblance to the viscous Burgers equation, and the emergence of a downscale energy cascade, it has since become a standard one-dimensional model of spatiotemporal chaos~\cite{CH,GJO}.

We consider real, smooth solutions of \eqref{KS} with spatial period $L$ and zero mean; well-posedness is classical~\cite{Tadmor}. Write $\av{f}=L^{-1}\int_0^L f(x)\,dx$ and $e(t)=\av{u(t)^2}$. We call $e$ the mean energy density, that is, the energy per unit length up to a factor of two. The energy identity
\[
 \tfrac12 e'=\av{u_x^2}-\av{u_{xx}^2}
\]
does not provide a bound independent of initial data, since low Fourier modes are unstable. Nonlinear transport must therefore enter the estimate, even though it conserves energy.

Numerical studies suggest that the mean energy density on large domains remains bounded independently of $L$~\cite{WH,Wittenberg}. In the unnormalized $L^2(0,L)$ norm this corresponds to an absorbing radius of order $L^{1/2}$, a sharp scale since a nonzero periodic equilibrium~\cite{Michelson} can be repeated on any integer multiple of its period. Background-flow arguments first gave a radius of order $L^{5/2}$ for odd solutions~\cite{NST}, followed by dissipativity without symmetry~\cite{Ilyashenko} and an $L^{8/5}$ bound~\cite{CEES}, a translated background construction~\cite{Goodman}, and an $L^{3/2}$ bound~\cite{BG}. Giacomelli and Otto~\cite{GO} treated large scales as a perturbation of Burgers' equation, obtaining $o(L^{3/2})$. Bounds for averaged spatial increments and fractional derivatives then gave a root-mean-square $L^2$ radius $O(L^{5/6}(\log L)^{5/3+\varepsilon})$~\cite{Otto}, subsequently improved to logarithmic exponent $1/2+\varepsilon$~\cite{GJO}. Ingimarson, Kukavica, and Xu~\cite{IKX} proved an instantaneous $O(L^{5/6})$ radius. At finite periods, polynomial auxiliary functionals give nearly sharp time-average bounds for odd solutions~\cite{GF}.

We prove the conjectured scaling for time averages without symmetry restrictions, and an instantaneous bound with a single logarithmic loss.
\begin{theorem}[Time-averaged mean energy density]\label{main}
Let $L\ge1$ and let $u$ be a smooth, real, mean-zero solution of \eqref{KS} with period $L$ on $[0,\infty)$. There is an absolute constant $C$ independent of $L$ and of the initial data such that
\begin{equation}
 \int_s^{s+r} e(t)\,dt \le C(L+r),
 \qquad s\ge L+2,\quad r\ge0.
 \label{mean}
\end{equation}
In particular,
\[
 \limsup_{T\to\infty}\frac1T\int_0^T e(t)\,dt\le C.
\]
\end{theorem}

\begin{corollary}[Instantaneous mean energy density]\label{cor:instantaneous}
Under the hypotheses of Theorem~\ref{main}, there is an absolute constant $C$ independent of $L$ and of the initial data such that
\begin{equation}
 e(T)\le C\log(2L),\qquad T\ge2L+2.
 \label{pointwise}
\end{equation}
In particular, $\limsup_{t\to\infty}\|u(t)\|_{L^2(0,L)}\le C\sqrt{L\log(2L)}$.
\end{corollary}

The idea is to exploit the primitive of $u$, whose spatial mean decreases at a rate proportional to the mean energy density. When only nonlinear transport is retained, the primitive solves a Hamilton--Jacobi equation and is described by the Hopf--Lax formula. Hopf--Lax comparisons have recently been used on the real line~\cite{LKQZ}; here we seek a comparison uniform in the period and initial data. We first derive the energy bounds from this comparison, then prove the comparison by local energy estimates and an exponentially weighted integral. We write $X\ls Y$ for $X\le CY$ with an absolute constant $C$ that may change between occurrences.

\section{The reduction to a comparison principle}

Choose the additive constant in the periodic primitive so that
\begin{equation}
 h_x=u,\qquad h_t=-u^2/2-u_x-u_{xxx},\qquad \av{h}'=-e/2.
 \label{primitive}
\end{equation}
For $d>0$ let
\[
 (S_df)(x)=\min_{y\in\R}\{f(y)+(x-y)^2/(2d)\}.
\]
This is the solution at time $d$ of the inviscid Hamilton--Jacobi equation $h_t+h_x^2/2=0$, with $h(0)=f$; $S_dS_s=S_{d+s}$.
\begin{lemma}[Backward comparison]\label{contact}
There is an absolute constant $C$ such that
\begin{equation}
 S_{d+s}h(t-s)(x)\le S_dh(t)(x)+C
 \qquad(t\ge2,\ d\ge10,\ 0\le s\le1)
 \label{step}
\end{equation}
for every $x\in\R$.
\end{lemma}

Taking $d\to\infty$ in \eqref{step} with $s=1$ gives $\min h(t-1)\le\min h(t)+C$. Set $m(t)=\min_{t\le q\le t+2,\,x\in[0,L]}h(q,x)$. Then $m(t+1)\ge m(t)-C$: a new smaller minimum must occur at $\tau\in(t+2,t+3]$, so the comparison at $\tau$ applies. For a time average, we need not construct a decreasing Lyapunov function. The nonnegative, additive-constant-independent auxiliary function
\[
 V(u(t))=2\left(\av{h(t)}-\int_0^1 m(t+r)\,dr\right)
\]
depends only on the state through its evolution over three time units. By \eqref{primitive}, $e+V'=2(m(t)-m(t+1))\le2C$. Integrating already gives the long-time average bound, without any prior absorbing-radius estimate.

\subsection{Time-averaged mean energy density over finite intervals}
For the finite-window bound, iterate \eqref{step} from $d=10$ in $\lceil r\rceil$ steps. As $S_{10}h(T)\le h(T)$, for $1\le r\le T-2$,
\[
 A(r):=\tfrac12\int_{T-r}^T e(t)\,dt\le Cr+\av{h-S_{10+r}h}(T-r).
\]
At any fixed time, $h-S_dh\le\operatorname{osc}h\le L\sqrt e$. A second estimate follows by writing $h(x)-h(y)-|x-y|^2/(2d)$ as the integral of $u(x-z)-z/d$ for $y\le x$, and of $-u(x+z)-z/d$ for $y\ge x$. Bounding each integrand by its positive part gives
\[
 h(x)-S_dh(x)\le\int_0^\infty\!\big((u(x-z)-z/d)_++(-u(x+z)-z/d)_+\big)\,dz.
\]
The spatial average of the right-hand side is $de/2$, since $\int_0^\infty(c-z/d)_+\,dz=d(c_+)^2/2$. As $A'=e(T-r)/2$, we have
\begin{equation}
 A\le Cr+\min\{(10+r)A',L\sqrt{2A'}\}. \label{A}
\end{equation}
For $F=A-Cr$, the second bound gives $F'\ge F_+^2/(2L^2)-C$. If $F(r_0)>\max(4,2\sqrt C)L$, then $(1/F)'\le-1/(4L^2)$ and $F$ must blow up in less than $L$ units of $r$. This is impossible when $r_0+L\le T-2$, and proves \eqref{mean} for $r\ge1$; extend shorter intervals to length one.

\subsection{Proof of Corollary~\ref{cor:instantaneous}}
The first bound in \eqref{A} gives $(A/(10+r))'\ge-C/(10+r)$. Integrate up to $L$ and use \eqref{mean}, obtaining $A(r)/r\ls 1+\log(L/r)$ for $1\le r\le L$ and $T\ge2L+2$. Finally,
\[
 e'/2=e/4-\av{(u_{xx}+u/2)^2}\le e/4.
\]
Averaging $e(T)\le e^{1/2}e(t)$ over $[T-1,T]$ yields \eqref{pointwise}. The logarithm arises from the integral of $(10+r)^{-1}$.

\section{Proof of the backward comparison}\label{sec:contact}

At a minimizing point of $S_dh(t,x)$ the primitive lies above a parabola after subtraction of its tangent line. We exploit this in a moving frame over the preceding two time units.

\subsection{Moving coordinates}
At a minimizer $y$ for $S_dh(t,x)$ put $b=(x-y)/d$ and, for $-2\le\tau\le0$, set
\[
 g(\tau,z)=h(t+\tau,y+b\tau+z)-h(t,y)-bz-b^2\tau/2,\qquad v=g_z.
\]
Then $v$ solves KS with mean $-b$, $g_\tau=-v^2/2-v_z-v_{zzz}$, $g(0,0)=0$ and $g(0,z)\ge-z^2/20$ by minimality. The estimates below are uniform in $b$. All integrals in the moving coordinates are over $\R$ unless otherwise indicated. For a smooth even probability bump $\phi$ on $[-1,1]$ with $\int(\phi'^2+\phi'''^2)/\phi<\infty$, set
$H_l(\tau,z)=\int\phi(y)g(\tau,z+ly)\,dy$, $H=H_1$. Here $l$ is the averaging radius. Differentiating along a path $\tau\mapsto (l(\tau),z(\tau))$ with $0<l\le1$,
\begin{equation}
 \frac{d}{d\tau}H_l(\tau,z)\le -\tfrac14\int\phi(y)v(\tau,z+ly)^2dy+
 C(l^{-6}+|l'|^2+|z'|^2).
 \label{path}
\end{equation}
Indeed, after integration by parts the remaining terms besides $-\frac12\int\phi v^2$ are $\int v(l^{-1}\phi'+l^{-3}\phi'''+(z'+l'y)\phi)$; use weighted Cauchy--Schwarz. It suffices to bound $H(-1,0)$ above. Since $H_\tau\le C$, this bounds $H(-s,0)$ for every $0\le s\le1$. The competitor $y-bs+z$ in \eqref{step} has excess $g(-s,z)+z^2/(2(d+s))$ over $S_d h(t,x)$. Its $\phi$-average is at most $H(-1,0)+C$ by \eqref{path}.

\subsection{A local energy bound}

We argue by contradiction. Suppose there is a sequence of solutions and contact points for which $H(-1,0)\to\infty$. Maximize $e^{-1/(2-q)}H(-q,0)$ on $[1,2)$ (extend by zero at 2), and set $B^2=H(-q,0)$. Then $B\to\infty$, $(2-q)^{-1}\le2\log B$ eventually. For $\epsilon=(\log B)^{-3}$ we have $q+4\epsilon<2$ and $H(-q-4\epsilon,0)\le2B^2$ since the ratio of weights is $\exp(O(1/\log B))$. In this proof we write $X\bd Y$ when $X\le C(1+\log B)^k Y$ for some absolute constants $C,k>0$. In particular these constants are independent of the spatial scale $R$ introduced below.

For any $R\ge B$ put $\chi=(1+z^2/R^2)^{-2}$, $\psi=\chi^4$, $I=\int\chi v^2$. Integrating \eqref{path} with $l=1$ along straight paths from $(-q-4\epsilon,0)$ gives $H(-q-3\epsilon,z)\ls B^2+z^2/\epsilon$, while $H(0,z)\ge-(z^2+1)/20$. Integrate \eqref{path} at fixed centers against $\chi$. Since $\phi*\chi\ge c\chi$ for an absolute $c>0$,
\[
 \int_{-q-3\epsilon}^0 I\,d\tau\bd R^3 .
\]
Choose $s_0\in[-q-3\epsilon,-q-2\epsilon]$ with $I(s_0)\bd R^3$. On $[s_0,0]$ put $E=\int\psi v^2$, $W=\int\psi v_z^2$, $D=\int\psi v_{zz}^2$. Integration by parts gives
\[
 E'/2=W-D+\int\psi'v^3/3-\int(\psi''+\psi'''')v^2/2+2\int\psi''v_z^2.
\]
The integrations by parts on $\R$ are valid because $v$ and its derivatives are periodic and the weights decay at infinity. Since $|\psi^{(j)}|\ls R^{-j}\psi$ and $W=-\int\psi v v_{zz}+\tfrac12\int\psi''v^2\le\sqrt{ED}+CE$ by parts, $E'+D\ls E+R^{-1}\int\psi|v|^3$.

To bound the cubic term, we interpolate between the energy with weight $\psi$ and the space--time estimate with weight $\chi$.
For $f=\sqrt\psi\,v$, integrating $(f^2)'$ gives the inequality $\|f\|_\infty^2\le2\|f\|_2\|f'\|_2$ and the bound on $W$ then gives $\|f\|_\infty\ls E^{3/8}(E+D)^{1/8}$. Since $\sqrt\psi\le\psi^{1/8}\chi^{7/8}$,
\[
 \int\psi|v|^3\le\|f\|_\infty\int\sqrt\psi v^2\ls E^{1/2}(E+D)^{1/8}I^{7/8}.
\]
Integrate the energy inequality with an exponential factor and use H\"older in time. With $\mathcal{L}=1+\sup E+\int D$ on $[s_0,0]$ this gives
\[
 \mathcal{L}\ls I(s_0)+R^{-1}(\sup E)^{1/2}\left(\int(E+D)\right)^{1/8}\left(\int I\right)^{7/8}+1.\]
Consequently, Young's inequality gives
\begin{equation}
 \mathcal{L}\bd R^3+R^{-1}\mathcal{L}^{5/8}(R^3)^{7/8},
 \qquad \mathcal{L}\bd R^{13/3}.
 \label{local-L}
\end{equation}

\subsection{Bounds on the primitive}

We need two lower bounds for $g$. The first is valid at all spatial points, and the second is stronger near the origin at a suitable earlier time.

For $|z|\le R$ and $-q-\epsilon\le\tau\le0$, put $\delta=R^{-3/4}$. At time $\tau$, $|g-H_\delta|\ls\sqrt{\delta \mathcal{L}}$ by Cauchy--Schwarz on $[-2R,2R]$, where $\psi$ is bounded below. Integrate \eqref{path} from $\tau$ to zero at fixed center with radius $l=\min(1,(\delta^4+s)^{1/4})$ at elapsed time $s$. Until $l$ reaches one, $l'=l^{-3}/4$, so the integrated cost is $O(1+\delta^{-2})$. Using the terminal lower bound and \eqref{local-L}, we find
\[
 g(\tau,z)\ge-z^2/20-C(1+\delta^{-2}+\sqrt{\delta \mathcal{L}})
 \ge-z^2/20-CR^{11/6}.
\]
In the last inequality we used $13/6-3/8=43/24<11/6$, which absorbs the powers of $\log B$ in \eqref{local-L}. Taking $R=B+|z|$ gives a lower bound on the whole line.

For the second estimate, choose $s_1\in[-q-\epsilon,-q]$ with $I(s_1)\bd B^3$ at $R=B$. By \eqref{path}, $H(s_1,0)\ge B^2-C$. Integrating $g_z=v$ from points in the support of $\phi$ to $z$ gives, for sufficiently large $B$,
\begin{equation}
 g(s_1,z)\ge B^2-C-C\sqrt{(1+|z|)I(s_1)}
 \ge B^2/2\qquad(|z|\le B^{49/50}).
 \label{high}
\end{equation}

\subsection{An auxiliary weighted integral}

We will contradict \eqref{high} by showing that an integral which is small at $s_1$ cannot become large by time zero. For $s_1\le\tau\le0$, let
\[
 \lambda=(1-\tau)^{-1},\qquad K=g+\lambda z^2/2,\qquad
 p=K_z,\qquad F=p^2/2,\qquad Q=p_z-\lambda+p_{zzz}.
\]
The quadratic contribution to $K$ ensures integrability and simplifies its evolution. Set $\eta=B^{19/10}$ and use the unnormalized integrals
\[
 [f]=\int_{\R} f e^{-K/\eta}\,dz,\qquad
 \mathcal A=[\eta+F],\qquad M_j=[p^j],\qquad U=[p_{zz}^2].
\]
Since $\lambda\ge1/3$, the preceding lower bound (with $R=B+|z|$) gives
\begin{equation}
 K\ge z^2/10-CB^{11/6}.
 \label{Klower}
\end{equation}
In particular $K\ge z^2/20$ for $|z|\ge B$ when $B$ is sufficiently large. This bound and periodicity of $v$ justify the integrations by parts.

Write $\mathcal D=\partial_\tau-\lambda z\partial_z$. Direct differentiation gives
$\mathcal D K=-F-Q$ and $\mathcal D p=\lambda p-pp_z-Q_z$.
Consequently,
\[
 \frac{d}{d\tau}[f]=[\mathcal D f-\lambda f+f(F+Q)/\eta],
 \qquad [f_z]=[pf]/\eta.
\]
Using the latter identity to integrate $pQ_z$ and $p^2p_z$ gives
\begin{equation}
 \mathcal A'=\left[-\lambda\eta+(1+\lambda)F-\frac{p^4}{12\eta}
                  +(1+p_z-F/\eta)Q\right].
 \label{Aderiv}
\end{equation}
We estimate the last term in \eqref{Aderiv}. The part containing $p_{zzz}$ is
\[
 -U+[(2pp_z+p)p_{zz}]/\eta-[p^3p_{zz}]/(2\eta^2).
\]
By Young's inequality this and the part containing $p_z-\lambda$ are bounded above by
\[
 -3U/4+C\big(\mathcal A+[p_z^2]+[p^2p_z^2]/\eta^2+
                   M_4/\eta^2+M_6/\eta^4\big).
\]
Integration by parts yields
\[
 [p_z^2]=-[pp_{zz}]+M_4/(3\eta^2),\qquad
 3[p^2p_z^2]=-[p^3p_{zz}]+M_6/(5\eta^2).
\]
Using Young's inequality again, and taking $\eta$ large enough to absorb the term $M_4/\eta^2$ into the negative fourth moment in \eqref{Aderiv}, we obtain
\begin{equation}
 \mathcal A'\le C\mathcal A-c(U+M_4/\eta)+CM_6/\eta^4
 \label{growth}
\end{equation}
with some absolute $c>0$.

We next control the sixth moment. Let
$r(\tau)=\int_{|z|>B}p^6e^{-K/\eta}\,dz$ and
$N=\int_{-B}^B p^2\,dz$.
The local estimate \eqref{local-L} with $R=B$ implies $N\ls B^{9/2}$ uniformly on $[s_1,0]$. To estimate the integral of $p^6e^{-K/\eta}$ on $[-B,B]$, bound it by $N$ times the maximum of $p^4e^{-K/\eta}$ on this interval. Bound this maximum by the interval average plus the integral of the absolute derivative. Cauchy--Schwarz then gives
\[
 M_6\le r+CN\left(M_4/B+
      \sqrt{M_4}\left([p^2p_z^2]^{1/2}+\sqrt{M_6}/\eta\right)\right).
\]
Put $X=M_6/\eta^4$ and $Y=U+M_4/\eta$. The second integration-by-parts identity above gives $[p^2p_z^2]\ls\eta^2(X+Y)$. Thus
\[
 X\le \frac{r}{\eta^4}+
 C\left(\frac{N}{B\eta^3}+\frac{N}{\eta^{5/2}}\right)(X+Y).
\]
Both coefficients tend to zero as $B\to\infty$. Absorbing their contributions in this inequality and \eqref{growth} yields
\begin{equation}
 \mathcal A'\le C\mathcal A+Cr.
 \label{auxgrowth}
\end{equation}

It remains to estimate the integral of $r$ in time and the value of $\mathcal A$ at $s_1$. For the former, \eqref{Klower} implies
$\psi^{-3}e^{-K/\eta}\ls e^{-cB^{1/10}}$ for $|z|>B$ and $R=B$.
Writing $f=\sqrt\psi\,v$, as in the local energy estimate, we have
$\int f^6\le E\|f\|_\infty^4\ls E^{5/2}(E+D)^{1/2}$.
Since $p=v+\lambda z$ and the polynomial moments of the Gaussian decay are bounded by powers of $B$, it follows from \eqref{local-L} that
$\int_{s_1}^0 r\,d\tau=O(B^{-10})$.

By \eqref{high}, the bound \eqref{Klower} outside $|z|\le B^{49/50}$, and $49/25>11/6$, we have
$K(s_1,z)\ge c B^{49/25}+c z^2$ throughout $\R$. Because $49/25>19/10$, \eqref{local-L} bounds $\mathcal A(s_1)$ by $O(B^{-10})$: the exponentially small factor dominates the polynomial bound on the weighted integral of $p^2$. Integrating \eqref{auxgrowth} now gives $\mathcal A(0)=O(B^{-10})$.

On the other hand, $g(0,0)=0$ and Cauchy--Schwarz imply
$|g(0,z)|\ls\sqrt{|z|\mathcal{L}}$ for $|z|\le B^{-2}$, using $R=B$. Hence $K(0,z)=o(\eta)$ there, by \eqref{local-L}. It follows that
$\mathcal A(0)\gtrsim\eta B^{-2}=B^{-1/10}$, a contradiction.
This proves that $H(-1,0)$ is uniformly bounded, establishing Lemma~\ref{contact} and hence Theorem~\ref{main} and Corollary~\ref{cor:instantaneous}. \hfill$\square$

\subsection*{AI Use Disclosure}
The mathematical results presented here were obtained by an extensively AI-assisted research process, using ChatGPT Astra 6.3 with many human prompts. The mathematical argument has been separately audited using Astra 6.3 and Claude Opus 5.6. This text was drafted by Astra 6.3 and edited by the human authors. The authors have reviewed the mathematical arguments and believe them to be correct. A fully human-written exposition with further independent verification is in preparation.

\end{document}